\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Sharp stability bounds for equivariant reconstruction of projections},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\N}{\mathcal N}
\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Qs}{Q_{\rm sp}}
\newcommand{\Qi}{Q_{\rm iso}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\rank}{rank}

\begin{document}
\title[Equivariant reconstruction of projections]{Sharp stability bounds for equivariant reconstruction of projections}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, all proofs and the \LaTeX{} source.
It also carried out the literature search, proof checks and numerical tests.}

\begin{abstract}
    We assign to each probability measure on orthogonal projections a random projection on a common probability space.
    Point masses must give constant projections, and unitary conjugation must commute with the assignment at the same random parameter.
    In the normalized trace norm on $n$ by $n$ matrices the least Lipschitz constant from Wasserstein distance to mean distance has order $\log n$.
    The lower bound uses Gaussian random subspaces and a rank-one perturbation.
    The upper bound uses isotonic regression of shifted eigenvalues.
    For the spectral projections of the mean we compute the exact Lipschitz constant, asymptotic to $\sqrt{2n}$.
    This constant is optimal even among all rules preserving the mean and returning projections that commute with it.
    We determine the optimal trace norm modulus at every scale up to absolute factors.
    For higher Schatten exponents we determine the joint order of the optimal H\"older constant in the dimension and the exponent.
    In a noncommutative finite tracial von Neumann algebra the largest attainable H\"older exponent for $1<p<\infty$ is $1/p$.
\end{abstract}

\maketitle

\section{Introduction}

How stably can one turn a distribution of projections into a single random projection if the rule must respect every change of orthonormal basis?
We allow the output distribution to change.
The two requirements are exact recovery of deterministic data and compatibility with conjugation without changing the random parameter.
Even with this freedom there is a dimension-dependent loss in the trace norm.

Let $\M$ be a von Neumann algebra with a faithful normal trace $\tau$ satisfying $\tau(1)=1$.
Write $\PP$ for its orthogonal projections and put
$$
    \|X\|_p=\tau(|X|^p)^{1/p},\qquad
    \rho_p(P,R)=\|P-R\|_p,\qquad 1\le p<\infty .
$$
For the matrix algebra $M_n=M_n(\C)$ we use $\tau=\Tr/n$.
Write $W_p$ for the Wasserstein distance of order $p$ on Radon probability measures on $\PP$, with ground metric $\rho_p$.
Thus
$$
    W_p(\mu,\nu)^p=\inf_\gamma\int\|P-R\|_p^p\,d\gamma(P,R),
$$
where $\gamma$ ranges over the couplings.
We write $W_1^{(p)}$ for the distance of order one with the same ground metric.

A profile is a strongly measurable projection-valued function on a probability space $(\Omega,\mathbb P)$, taken up to almost everywhere equality.
For two profiles put
$$
    d_p(F,G)^p=\int_\Omega\|F(\omega)-G(\omega)\|_p^p\,d\mathbb P(\omega).
$$
A reconstruction $Q$ assigns profiles on one fixed probability space to all the measures above.
For a unitary $U$ write $g_U(P)=UPU^*$.
Call $Q$ admissible if
\begin{equation}\label{eq:rules}
    Q(\delta_P)=P,\qquad Q((g_U)_*\mu)=UQ(\mu)U^* .
\end{equation}
The second equality holds as an equality of profiles for each $U,\mu$.
In particular, any symmetry of the input fixes the output almost surely.
For example, the uniform law on the two coordinate lines in $\C^2$ is invariant under their interchange, although neither line is fixed by that interchange.
Preserving this law would be impossible.

We use the following scale in the upper bound and at the trace norm endpoint.
Define
\begin{equation}\label{eq:scale}
    H_{n,p}(h)=1+\min\left\{\log n,\ \log(1/h),\ \frac{1}{p-1}\right\},
       \qquad 0<h\le1,
\end{equation}
where the last entry is $+\infty$ for $p=1$.
All logarithms are natural.

For $Q$ on $M_n$ write
$$
    \omega_{Q,p}(h)=\sup_{W_p(\mu,\nu)\le h}d_p(Q(\mu),Q(\nu)),
    \qquad K_p(Q)=\sup_{\mu\ne\nu}
          \frac{d_p(Q(\mu),Q(\nu))^p}{W_p(\mu,\nu)} .
$$
Thus $K_p(Q)$ is the $p$-th power of the best $1/p$-H\"older constant.

\begin{theorem}\label{th:main}
    There are absolute constants $c,C>0$ with the following properties.
    For every $n\ge2$ there is a single admissible rule $\Qi$ on $M_n$, independent of $p$ and $h$, such that
    \begin{equation}\label{eq:main}
        \sup_{W_1^{(p)}(\mu,\nu)\le h}
          d_p(\Qi(\mu),\Qi(\nu))^p\le C h H_{n,p}(h).
    \end{equation}
    Every admissible $Q$ on any common probability space satisfies
    \begin{align}
        \omega_{Q,1}(h)&\ge c h\log\big(e\min\{n,1/h\}\big),\label{eq:lowh}\\
        K_p(Q)&\ge c\left(1+\min\{\log n,1/(p-1)\}\right)
                 \qquad(1\le p<\infty).\label{eq:lowp}
    \end{align}
\end{theorem}

In particular the least possible Lipschitz constant at $p=1$, understood as an infimum, has order $1+\log n$.
Taking the supremum over dimensions gives the optimal order $h\log(e/h)$ for the modulus at this endpoint.
For $1<p\le2$, the best dimension-independent constant in $d_p^p\le K W_p$ has order $1/(p-1)$ as $p$ decreases to one.
The lower bound \eqref{eq:lowp} concerns the global constant.
It does not assert a matching lower estimate at every prescribed scale for $p>1$.

The natural first candidate takes all the spectral projections of the mean, with Lebesgue measure on $(0,1)$.
For a positive contraction $A$ put $E_A(s)=\ind_{[s,1]}(A)$ and define
\begin{equation}\label{eq:spectral}
    A_\mu=\int P\,d\mu(P),\qquad \Qs(\mu)(s)=E_{A_\mu}(s).
\end{equation}
This rule preserves the operator mean and has decreasing profiles.
In Section~\ref{sec:upper} we modify its eigenvalues while keeping the eigenspaces.
The original rule has the following exact cost.

\begin{theorem}\label{th:exact}
    Let $b_1=0$ and $b_n=(b_{n-1}+\sqrt{b_{n-1}^2+4})/2$ for $n\ge2$.
    In $M_n$ we have
    $$
        \Lip(\Qs:W_1\to d_1)
        =\sup_{0\le A,B\le1,\ A\ne B}
          \frac{d_1(E_A,E_B)}{\|A-B\|_1}
        =1+b_n,\qquad b_n\sim\sqrt{2n}.
    $$
    Every rule with decreasing profiles and operator mean $A_\mu$ agrees almost everywhere with the spectral profile.
    The same lower bound on the constant holds whenever the output has operator mean $A_\mu$ and commutes with it almost surely, even without monotonicity or equivariance.
\end{theorem}

For general finite tracial algebras we obtain the following characterization.
A von Neumann algebra is subhomogeneous if it is a finite direct sum of matrix algebras over abelian von Neumann algebras, with possibly different matrix sizes.

\begin{theorem}\label{th:algebra}
    Let $\M$ be as above.
    \begin{enumerate}
        \item For every $1\le p<\infty$ an admissible contraction from $W_p$ to $d_p$ exists if and only if $\M$ is abelian.
        \item For $1<p<\infty$ and nonabelian $\M$, the largest attainable H\"older exponent is $1/p$.
        It is attained by $\Qs$, even with $W_1^{(p)}$ in place of $W_p$.
        \item At $p=1$ an admissible Lipschitz rule exists if and only if $\M$ is subhomogeneous.
        For largest matrix size $N$ the infimum of the Lipschitz constants has order $1+\log N$, independently of the trace weights.
        In the absence of a Lipschitz rule every positive exponent below one is attained by $\Qs$.
    \end{enumerate}
\end{theorem}

\subsection*{Related work and outline}
A contracting barycenter map takes its values in the original metric space and respects point masses, as in Basso \cite[Definition~2.4]{Ba2024}.
Pairwise multimarginal transport as in Li and Anantharam \cite[(1.1)]{LiAn2019} asks for random variables with prescribed laws on a common space.
Condition \eqref{eq:rules} keeps the common parameter and imposes equivariance.
Antonini and Cavalletti \cite[Section~4]{AnCa2021} use measures on Grassmannians to study transport between quantum states.
For the relation between spectral gaps and weighted flags of real positive matrices see Buet and Pennec \cite[Proposition~1.11]{BuPe2026}.

Section~\ref{sec:obstruction} gives an obstruction already visible on two-point laws.
Section~\ref{sec:upper} proves the upper estimates.
The quadratic argument uses the joint distribution method of Connes as discussed by Popa \cite[pp.~57--58]{Po1998}.
For a related weighted threshold estimate see Regev and Vidick \cite[Claim~14]{ReVi2019}.
The perturbation estimates of Aleksandrov and Peller \cite[Theorem~5.8]{AlPe2009} and Caspers, Montgomery-Smith, Potapov and Sukochev \cite[Corollary~5.5]{CaMoPoSu2014} concern scalar functions of operators.
Individual thresholds are discontinuous, and we estimate an integral of norms over all thresholds.

The logarithmic obstruction in Section~\ref{sec:lower} uses one law on a Grassmannian and its unitary image.
A rank-one change in the matrix defining the law gives a cheap coupling.
Symmetries force every output into a diagonal algebra, where the same unitary has a high cost.
Section~\ref{sec:finite} passes from matrices to finite tracial algebras.
Finally Section~\ref{sec:tree} computes the exact constant in Theorem~\ref{th:exact} by ordering the gaps in the spectrum at random.

\section{Means and a two-point obstruction}\label{sec:obstruction}

On operator norm bounded sets all finite tracial $L^p$ norms give the same topology, by monotonicity of the norms and the uniform bound.
Positive contractions form a closed subset of $L^2(\M,\tau)$.
Indeed, a bounded net converging in $L^2$ has the same limit as any ultraweak cluster point, by testing against $\tau(Y^*\,\cdot\,)$ for $Y\in\M$.
Multiplication is continuous in $L^2$ on bounded sets, so $\PP$ is closed as well.
Radon probability measures are concentrated on separable sets by approximation with compact sets.
Thus the mean in \eqref{eq:spectral} is a Bochner integral in $L^2$ and a positive contraction.
Approximation by simple functions gives the same mean in every finite $L^p$, and
\begin{equation}\label{eq:mean}
    \|A_\mu-A_\nu\|_p\le W_1^{(p)}(\mu,\nu)\le W_p(\mu,\nu).
\end{equation}
The map $s\mapsto E_A(s)$ is left continuous in these norms by normality of the trace.
Functional calculus yields \eqref{eq:rules} and $\int_0^1 E_A(s)\,ds=A$.

If a profile $F$ on $(0,1)$ is decreasing off a null set and has mean $A$, then at each remaining $s$ the projection $F(s)$ commutes with $A$.
The restriction of $A$ to its range is at least $s$ and that to its kernel is at most $s$.
Thus
$$
    \ind_{(s,1]}(A)\le F(s)\le \ind_{[s,1]}(A).
$$
Only countably many point projections of $A$ are nonzero, proving uniqueness almost everywhere.

In an abelian algebra scalar integration gives
$$
    d_p(E_A,E_B)^p=\|A-B\|_1 .
$$
For any coupling of projection laws the right side for their means is bounded by the expected value of $\|P-R\|_1=\|P-R\|_p^p$.
This proves contractivity.
In the nonabelian case we will use a two-dimensional rotation inside a corner.

\begin{lemma}\label{lem:chain}
    Let $r,q$ be orthogonal equivalent nonzero projections in $\M$, put $f=r+q$ and choose $v$ with $vv^*=r$, $v^*v=q$.
    For $0\le\theta\le\pi/2$ set
    $$
        P_\theta=\cos^2\theta\,r+\sin^2\theta\,q+
               \sin\theta\cos\theta\,(v+v^*),\qquad
        \mu_\theta=\tfrac12(\delta_{P_\theta}+\delta_{P_{-\theta}}),
    $$
    using the same formula for negative angles.
    For any admissible $Q$ and any partition $0=\theta_0<\cdots<\theta_k=\pi/2$,
    \begin{align}
        W_p(\mu_\theta,\mu_\phi)&\le \tau(f)^{1/p}|\theta-\phi|,\label{eq:move}\\
        \sum_{j=1}^k d_p(Q(\mu_{\theta_j}),Q(\mu_{\theta_{j-1}}))^p
            &\ge\tau(f).\label{eq:chain}
    \end{align}
\end{lemma}

\begin{proof}
    The matrix units in the corner give
    $(P_\theta-P_\phi)^2=\sin^2(\theta-\phi)f$.
    Coupling equal signs proves \eqref{eq:move}.
    Conjugation by $2r-1$ interchanges the signs.
    Hence the output projections at the finitely many partition points commute with $r$ on one set of full measure.

    For any projections $S,T$ we have
    $$
        |\tau(S)-\tau(T)|\le \tau(|S-T|^p).
    $$
    Indeed the initial projection of the polar part of $TS$ is $S-S\wedge(1-T)$ and its final projection is dominated by $T$.
    On the range of $S\wedge(1-T)$ the difference acts as the identity.
    This gives one inequality and interchanging $S,T$ gives the other.
    Apply the estimate in each of the two blocks $r,1-r$ to consecutive output values.
    The two endpoint profiles are constant at $r,q$.
    The changes in their block traces cost at least $\tau(r)+\tau(q)$ in total, proving \eqref{eq:chain} after integration.
\end{proof}

Every nonabelian $\M$ contains such a pair.
For a noncentral projection $e$ the corner $e\M(1-e)$ is nonzero and the polar part of any nonzero member gives $v$.
A noncentral projection exists since spectral projections generate $\M$.
On equal subdivisions the upper bound for the sum in \eqref{eq:chain} under an $\alpha$-H\"older condition is a constant times $k^{1-p\alpha}$.
This excludes $p\alpha>1$.
In $M_n$ we may take $\rank r=\rank q=\lfloor n/2\rfloor$.
Using $k=\lceil\pi/(2h)\rceil$ gives, for every admissible rule,
\begin{equation}\label{eq:basic}
    \sup_{W_p(\mu,\nu)\le h}d_p(Q(\mu),Q(\nu))^p\ge c_0 h
    \qquad(n\ge2,\ 0<h\le1)
\end{equation}
with an absolute constant $c_0>0$.

For the endpoint we record how to pass to corners.
This will also be used for the dimension-dependent lower estimate.

\begin{lemma}\label{lem:corner}
    Suppose that $f\M f=M_m(\N)$ via a system of matrix units, with the normalized trace on the corner written as $\operatorname{tr}_m\otimes\sigma$, where $\operatorname{tr}_m=\Tr/m$.
    Restrict the input to projections of $M_m\otimes1$, extended by zero.
    The output commutes with $f$ almost surely.
    Its compression to $f$ is a projection in $M_m(Z(\N))$ almost surely, where $Z(\N)$ is the center of $\N$.
    The compression respects conjugations from $M_m$ and preserves constant inputs.
\end{lemma}

\begin{proof}
    The input is fixed by conjugation by $2f-1$ and by $(1_m\otimes V)+(1-f)$ for every unitary $V$ of $\N$.
    For each of these unitaries the fixed set is closed and has full output measure.
    All such sets contain the support of the output law, which itself has full measure by essential separability.
    Thus all commutations hold simultaneously.
    The entries of the compression commute with every unitary of $\N$.
    Finally extend an input unitary by the identity off $f$ and use \eqref{eq:rules}.
\end{proof}

Here and below the corner identification uses the $(1,1)$ corner as $\N$.
The trace formula follows by cyclicity and equality of the diagonal traces.

\begin{corollary}\label{cor:endpoint}
    In a nonabelian algebra every admissible rule at $p=1$ has Lipschitz constant at least $2/\sqrt3$.
\end{corollary}

\begin{proof}
    Take $\theta=\pi/6$ in Lemma~\ref{lem:chain}.
    By Lemma~\ref{lem:corner} and the sign symmetry, the compressed output for $\mu_\theta$ is diagonal with central projection entries.
    Splitting the center according to these two projections leaves just the four possibilities $0,f,r,q$.
    Their distances from $P_\theta$ in the normalized two by two trace norm are respectively $1/2,1/2,\sin\theta,\cos\theta$.
    Thus the output distance from the constant $P_\theta$ is at least $\tau(f)/2$.
    The input distance from $\delta_{P_\theta}$ is $\tau(f)\sin(2\theta)/2$.
\end{proof}

\section{Spectral estimates and isotonic regression}\label{sec:upper}

We first prove dimension-free estimates for the original spectral rule.
Define
$$
    H_p(h)=1+\min\{\log(1/h),1/(p-1)\}
$$
with the convention of \eqref{eq:scale}.
In particular $H_1(h)=\log(e/h)$.

\begin{lemma}\label{lem:threshold}
    If $A,B$ are positive contractions and $\|A-B\|_p\le h\le1$, $h>0$, then
    \begin{equation}\label{eq:threshold}
        d_p(E_A,E_B)^p\le C h H_p(h)
    \end{equation}
    with an absolute constant.
    For $p\ge2$ the right side may be replaced by $h$.
    In addition, if $0<\delta\le1$ and on a measurable set $J\subset(0,1)$ the distance of $s$ from both spectra is at least $\delta$, then
    \begin{equation}\label{eq:far}
        \int_J\|E_A(s)-E_B(s)\|_1\,ds
        \le C\log(e/\delta)\|A-B\|_1 .
    \end{equation}
\end{lemma}

\begin{proof}
    For finite spectra write $A=\sum a_i P_i$, $B=\sum b_j R_j$.
    The weights $\pi_{ij}=\tau(P_i R_j)$ are nonnegative and sum to one.
    Expanding the squares gives
    $$
        d_2(E_A,E_B)^2=\sum_{i,j}|a_i-b_j|\pi_{ij}
        \le\left(\sum_{i,j}|a_i-b_j|^2\pi_{ij}\right)^{1/2}
        =\|A-B\|_2 .
    $$
    Approximation of each operator by step functions of its own spectrum proves the same estimate in general, by the commuting case of the threshold identity.
    Since $\|P-R\|_\infty\le1$, this proves the assertion for $p\ge2$.

    Let $1\le p<2$ and $D=A-B$.
    We estimate $E_A(s)(1-E_B(s))$ in the norm
    $$
        N_p(X)=\left(\int_0^1\|X_s\|_p^p\,ds\right)^{1/p}.
    $$
    Subtracting $(1-E_A(s))E_B(s)$ gives the desired difference.
    The other product is handled by exchanging $A,B$ and taking adjoints.

    In the region $a\ge s>b$ put $u=a-s$, $v=s-b$.
    A rectangle denotes the product of the corresponding spectral projections of $A$ and $B$, in this order.
    The rectangle $0\le u<h$, $0<v<h$ contributes at most $h^{1/p}$ to $N_p$.
    Indeed the $p$-th power is bounded by the integrated trace of the left projection, at most $h$.
    For $r=h,2h,4h,\ldots$ with $r\le1$ split the layer $r\le\max(u,v)<2r$ into
    $$
        [r,2r)\times(0,2r),\qquad [0,r)\times[r,2r).
    $$
    The left and right projections $L_s,R_s$ in each product correspond to intervals of lengths at most $2r$, separated by at least $r$.
    The exponential formula for the Sylvester equation, discussed in \cite[Section~9]{BhRo1997}, gives
    \begin{equation}\label{eq:sep}
        L_sR_s=\int_0^\infty e^{-tA}L_s D R_s e^{tB}\,dt,\qquad
        \|L_sR_s\|_p\le r^{-1}\|L_s D R_s\|_p.
    \end{equation}
    The integrand is the negative derivative of $e^{-tA}L_s R_s e^{tB}$.
    The product of the two exponential norm bounds on the respective subspaces is at most $e^{-tr}$.

    For $s=s_0+2jr$ in $(0,1)$ the left projections are mutually orthogonal and so are the right projections.
    Hence
    $$
        \sum_j\|L_s D R_s\|_p^p
        =\left\|\sum_j L_s D R_s\right\|_p^p\le\|D\|_p^p .
    $$
    For the inequality average $(\sum_j\epsilon_j L_s)D(\sum_j\epsilon_j R_s)$ over independent symmetric signs, using the same sign on the two sides at index $j$.
    Both multipliers are contractions.
    Integration over $0\le s_0<2r$ and \eqref{eq:sep} bound the contribution of one rectangle by $2^{1/p}r^{1/p-1}\|D\|_p$ in $N_p$.

    The triangle inequality now yields
    $$
        d_p(E_A,E_B)\le C h^{1/p}
        \left(1+\sum_{j=0}^{\lfloor\log_2(1/h)\rfloor}2^{-j(p-1)/p}\right)
        \le C' h^{1/p}H_p(h).
    $$
    For $p>1$ the factor $H_p(h)^{p-1}$ is uniformly bounded since
    $(1+1/(p-1))^{p-1}\le e$.
    This proves \eqref{eq:threshold}, including the endpoint.
    To obtain \eqref{eq:far}, start the decomposition at $\delta$ and integrate only over $J$.
    The near rectangle vanishes and each scale costs at most $C\|D\|_1$.
\end{proof}

Together with \eqref{eq:mean} this proves attainability of the exponent in Theorem~\ref{th:algebra} and of all positive exponents below one at $p=1$.
In a fixed dimension we can remove all sufficiently small gaps from the output, while controlling how far the eigenvalues move when the input changes.

Let $T$ denote Euclidean nearest point projection onto the cone of nondecreasing real $n$-tuples.
For $0\le\lambda_1\le\cdots\le\lambda_n\le1$ put
\begin{equation}\label{eq:iso}
    x_i=\lambda_i-i/(2n),\qquad z=T(x),\qquad
    u_i(\lambda)=\min\{1,\max\{0,2z_i\}\}.
\end{equation}
If $A$ has eigenvalues $\lambda_i$ in increasing order, replace them by $u_i(\lambda)$ in an eigenbasis of $A$ to obtain $F(A)$.

\begin{lemma}\label{lem:iso}
    The operation $F$ is well defined, equivariant and fixes projections.
    For two such lists $\lambda,\beta$ we have
    \begin{align}
        0\le u_{i+1}(\lambda)-u_i(\lambda)
          &\le2\big(\lambda_{i+1}-\lambda_i-1/(2n)\big)_+,\label{eq:gap}\\
        \sum_i|u_i(\lambda)-u_i(\beta)|
          &\le2\sum_i|\lambda_i-\beta_i|.\label{eq:vector}
    \end{align}
\end{lemma}

\begin{proof}
    If $z_i<z_{i+1}$, the $i$-th fitted coordinate can be increased a little and the next one decreased a little, separately.
    Optimality implies $x_i\le z_i$ and $z_{i+1}\le x_{i+1}$.
    This gives \eqref{eq:gap}, including ties, so choices of bases within eigenspaces have no effect.
    For a list of zeros and ones, the shifted entries corresponding to zeros are nonpositive and those corresponding to ones are at least $1/2$.
    Clipping each of these two blocks to its respective range preserves order and can only improve the fit.
    Thus \eqref{eq:iso} restores the original list.

    The $\ell^1$ contraction property of $T$ follows from Yang and Barber \cite[Theorem~1 and Lemma~1]{YaBa2018}.
    Here is a direct proof.
    For $x\le y$ coordinatewise, replacing $T(x),T(y)$ by their coordinatewise minimum and maximum cannot increase the sum of the two squared errors.
    By uniqueness both fits are unchanged, so $T$ preserves order.
    Varying a fit by constants shows that it preserves the sum of the entries.
    Consequently
    $$
        \sum_i|T(x)_i-T(y)_i|
        \le\sum_i\big(T(x\vee y)_i-T(x\wedge y)_i\big)
        =\sum_i|x_i-y_i|.
    $$
    Scaling and clipping give \eqref{eq:vector}.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:main}]
    The preceding lemma shows that the rule
    $$
        \Qi(\mu)=E_{F(A_\mu)}
    $$
    is admissible.
    Write $A=A_\mu$, $B=A_\nu$ with ordered eigenvalues $\lambda,\beta$.
    If $W_1^{(p)}(\mu,\nu)\le h$, then
    $$
        n^{-1}\sum_i|\lambda_i-\beta_i|\le\|A-B\|_1\le\|A-B\|_p\le h .
    $$
    For the first inequality compare both lists to that of $B+(A-B)_+$, using eigenvalue monotonicity and subtracting traces.

    Let $\varphi$ be the nondecreasing piecewise linear interpolation taking $\lambda_i$ to $u_i(\lambda)$, extended constantly outside the list.
    Its Lipschitz constant is at most two.
    For effects $A,D$ the change of threshold gives
    \begin{equation}\label{eq:reweight}
        d_p(E_{\varphi(A)},E_{\varphi(D)})^p
        =\int_0^1\varphi'(s)\|E_A(s)-E_D(s)\|_p^p\,ds .
    \end{equation}
    Indeed on each interval of positive slope we change variables linearly, and thresholds outside the range give equal projections.
    In the eigenbasis of $B$ we also have
    $$
        d_p(E_{\varphi(B)},E_{F(B)})^p
        =n^{-1}\sum_i|\varphi(\beta_i)-u_i(\beta)|
        \le4h
    $$
    by inserting $\varphi(\lambda_i)$ and using \eqref{eq:vector}.
    Thus for $1\le p\le2$ the triangle inequality and Lemma~\ref{lem:threshold} give an upper bound $C h H_p(h)$ for the $p$-th power of the output distance.
    For $p>2$ use $d_p^p\le d_2^2$ for projection profiles and $\|A-B\|_2\le h$ to get $Ch$ without raising a constant to the power $p$.

    To see the dimensional cutoff, let $B'$ have eigenvalues $\lambda_i$ in the ordered eigenbasis of $B$.
    Then $\|A-B'\|_1\le2h$, and \eqref{eq:vector} gives
    $d_1(E_{F(B')},E_{F(B)})\le2h$.
    In \eqref{eq:reweight} for $A,B'$ and $p=1$ only common spectral gaps of length greater than $1/(2n)$ contribute, by \eqref{eq:gap}.
    On each gap the integrand is constant almost everywhere.
    Twice the integral over its middle half therefore suffices.
    There the distance to both spectra is at least $1/(8n)$.
    Using \eqref{eq:far} on the union of the middle halves gives
    $$
        d_p(E_{F(A)},E_{F(B)})^p
        \le d_1(E_{F(A)},E_{F(B)})\le C h\log(en).
    $$
    Taking the better bound proves the assertion.
\end{proof}

\begin{remark}\label{rem:tiny}
    For each fixed $n$ and $p>1$ the modified rule satisfies
    $$
        \limsup_{h\downarrow0}\frac{\omega_{\Qi,p}(h)^p}{h}\le2 .
    $$
    Indeed use $B'$ as in the preceding proof.
    At a contributing gap its length is at least $1/(2n)$.
    The two spectra coincide, so \eqref{eq:sep} applied across this gap gives
    $\|E_A(s)-E_{B'}(s)\|_\infty\le4n\|A-B'\|_\infty$
    by the same integral in operator norm.
    This is at most $8n^2h$.
    The distance between the reweighted profiles is thus $O_n(h)$ by \eqref{eq:reweight}.
    In the common basis for $B',B$, \eqref{eq:vector} bounds the $p$-th power of the remaining distance by $2h$.
    The triangle inequality gives the assertion.
    This illustrates why \eqref{eq:lowp} is a statement about the global constant.
\end{remark}

\section{An obstruction for every rule}\label{sec:lower}

We construct the two inputs in an even dimension $m=2k$.
We will later repeat the construction in several identical blocks.
Throughout this section $c,C$ denote positive absolute constants whose values may change.

\subsection*{A change of basis}
We need a unitary which mixes many nearby coordinates and at the same time changes a suitable positive matrix by rank one, up to a scalar.
The product formulas below are the usual rank-one interlacing formulas, compare Gebert \cite[Lemma~3.4 and Appendix~A]{Ge2018Fr}.
We include the calculation because a lower bound uniform in the position of the two indices is important here.

\begin{lemma}\label{lem:cauchy}
    Put $a=\exp(1/\sqrt m)$, $x_i=a^{2i}$ for $1\le i\le m$, and $D=\diag(x_i)$.
    There are a real orthogonal matrix $U$ and a vector $w$ with
    \begin{equation}\label{eq:rankone}
        aUDU^*=D+ww^*,\qquad
        |U_{ij}|^2\ge \frac{c}{(j-i)^2}
        \quad(1\le j-i\le\sqrt m).
    \end{equation}
\end{lemma}

\begin{proof}
    Set $y_i=ax_i$.
    The two lists strictly interlace, starting with $x_1$.
    Partial fractions give
    $$
        \prod_l\frac{z-y_l}{z-x_l}=1-\sum_i\frac{A_i}{z-x_i},
        \qquad
        \prod_l\frac{z-x_l}{z-y_l}=1+\sum_j\frac{B_j}{z-y_j},
    $$
    where
    $$
        A_i=(y_i-x_i)\prod_{l\ne i}\frac{y_l-x_i}{x_l-x_i},\qquad
        B_j=(y_j-x_j)\prod_{l\ne j}\frac{x_l-y_j}{y_l-y_j}
    $$
    are positive.
    Take $w_i=\sqrt{A_i}$.
    Evaluating the first identity and its derivative at $y_j$ shows that
    $$
        U_{ij}=\frac{\sqrt{A_i B_j}}{y_j-x_i}
    $$
    gives normalized eigenvectors of $D+ww^*$ with eigenvalues $y_j$.
    The eigenvalues are distinct, proving orthogonality and the first assertion.

    Write $L_0=R_0=1$ and put
    $$
        L_s=\prod_{l=1}^s\frac{1-a^{1-2l}}{1-a^{-2l}},\qquad
        R_s=\prod_{l=1}^s\frac{1-a^{-1-2l}}{1-a^{-2l}} .
    $$
    Direct substitution gives
    $$
        \frac{A_i}{(a-1)x_i}=a^{m-i} L_{i-1}R_{m-i},\qquad
        \frac{B_j}{(a-1)x_j}=a^{j-m} R_{j-1}L_{m-j}.
    $$
    For $t=\log a$ the product of the two factors at index $l$ equals
    $$
        1-\frac{\sinh^2(t/2)}{\sinh^2(lt)}
        \ge 1-\frac1{4l^2}.
    $$
    Hence $L_sR_s\ge1-\sum_{l\ge1}1/(4l^2)\ge1/2$.
    Since $R_s$ increases, for $i<j$ the product of the four partial products above is at least $1/4$.
    With $r=j-i$ this yields
    $$
        |U_{ij}|^2\ge
          \frac{(a-1)^2a^{2r}}{4(a^{2r+1}-1)^2}
          \ge\frac{a^{-2r}}{4(2r+1)^2}.
    $$
    This proves \eqref{eq:rankone}.
\end{proof}

\subsection*{Two close laws}
Let $Z$ be an $m$ by $k$ matrix of independent standard complex Gaussian entries, with density $\pi^{-1}e^{-|z|^2}$ for each entry.
Write $P(V)$ for the projection onto the column space of $V$ and let $\mu$ be the law of $P(DZ)$.
This family of Gaussian distributions on Grassmannians was studied, for example, by Auderset, Mazza and Ruh \cite[Section~1]{AuMaRu2008}.
We use the invariance of $Z$ under left unitary multiplication.
Let $P_0$ project onto the last $k$ coordinates and set $\nu=(g_U)_*\mu$.

\begin{lemma}\label{lem:laws}
    The law $\mu$ is invariant under diagonal unitaries.
    The measures $\mu,\nu$ have a coupling supported on pairs with $\rank(P-R)\le2$.
    Moreover
    \begin{equation}\label{eq:near}
        \int\|P-P_0\|_1\,d\mu(P)\le C\frac{\log m}{\sqrt m}
    \end{equation}
    in normalized trace norm.
\end{lemma}

\begin{proof}
    Diagonal unitaries commute with $D$.
    The law of $P((D+ww^*)Z)$ is $\nu$ by \eqref{eq:rankone}, since the scalar $a$ does not change the column space.
    Use the same $Z$ for both matrices.
    They have rank $k$ almost surely and agree on the kernel of $w^*Z$.
    Their ranges thus meet in dimension at least $k-1$, giving the rank bound.

    Write $Z$ in upper and lower square blocks $Z_1,Z_2$ and decompose $D$ accordingly.
    The range of $DZ$ is the graph over the last $k$ coordinates of
    $$
        T=D_1 Z_1 Z_2^{-1}D_2^{-1}.
    $$
    Outside an event of probability $O(m^{-2})$ we have
    $$
        \|Z_1\|_\infty\le m^2,\qquad \|Z_2^{-1}\|_\infty\le m^3 .
    $$
    The first bound follows from the second moment of the Hilbert--Schmidt norm.
    For the second, condition on all but one column of $Z_2$.
    The probability that its distance from the span of the others is below $m^{-2}$ is at most $m^{-4}$ by the one-dimensional complex Gaussian density.
    The reciprocal distances are the row norms of the inverse.
    A union bound and the Hilbert--Schmidt estimate give the assertion.

    For large $m$ put $l=\lceil 4\sqrt m\log m\rceil<k$ and let $T'$ be obtained by setting the first $l$ columns of $T$ to zero.
    On the good event
    $$
        \|T'\|_\infty\le m^5 a^{-2l}\le m^{-3}.
    $$
    The graphs of $T,T'$ meet in dimension at least $k-l$, so their projections have normalized trace distance at most $2l/m$.
    The projection onto the graph of $T'$ differs from $P_0$ in operator norm by at most $\|T'\|_\infty$, as is seen on the singular vector planes.
    Integrating proves \eqref{eq:near}, after increasing the constant for the remaining dimensions.
\end{proof}

\subsection*{The cost of conjugating the output}
The sum across a spectral cut of squared overlaps with inverse-square decay also appears in the Anderson integral, for instance in Kn\"orr, Otte and Spitzer \cite[proof of Theorem~2.5, pp.~9--10]{KnOtSp2015}.
Here the entries of the output need not be arranged in order.
We use only their average distance from the two halves of the coordinate list.

\begin{lemma}\label{lem:mask}
    Suppose $0\le z_i\le1$ and $\sum_i|z_i-\ind_{\{i>k\}}|\le m/8$.
    For $U$ in Lemma~\ref{lem:cauchy} and $m$ sufficiently large,
    $$
        \sum_{i,j}|U_{ij}|^2 |z_i-z_j|\ge c\log m .
    $$
\end{lemma}

\begin{proof}
    For $1\le r\le\sqrt m$ take $l=\lfloor k/r\rfloor$ and $b=lr$.
    The sum of the differences at lag $b$ for the step sequence is $b$.
    By the assumed error bound,
    $$
        l\sum_{i=1}^{m-r}|z_i-z_{i+r}|
        \ge\sum_{i=1}^{m-b}|z_i-z_{i+b}|
        \ge b-m/4\ge m/8
    $$
    for large $m$.
    The first inequality is telescoping.
    Since $l\le m/(2r)$, the sum at lag $r$ is at least $r/4$.
    Now use \eqref{eq:rankone} and sum $1/r$.
\end{proof}

We can now finish the proof.
The argument only needs input laws of a single rank and uses no continuity assumption on $Q$.

\begin{proof}[Proof of the lower bounds in Theorem~\ref{th:main}]
    Fix an admissible $Q$.
    For \eqref{eq:lowh} take $p=1$, $R=\min\{n,1/h\}$ and $K=\omega_{Q,1}(h)/h$.
    For \eqref{eq:lowp} take $R=\min\{n,\exp(1/(p-1))\}$ and $K=K_p(Q)$.
    It suffices to show $K\ge c\log R$ for large $R$, in view of \eqref{eq:basic}.
    We may assume $K$ is finite.
    Let $m$ be the largest even integer at most $R$.
    Then $1\le p\le2$, $m^{1-1/p}\le e$ and $\log m\asymp\log R$.

    In either case for any two input laws $\alpha,\beta$ we have
    \begin{equation}\label{eq:unify}
        d_p(Q(\alpha),Q(\beta))^p\le K\big(W_p(\alpha,\beta)+1/m\big).
    \end{equation}
    Indeed only the first case needs explanation.
    Subdivide the segment of mixtures between the laws into
    $\max\{1,\lceil W_1(\alpha,\beta)/h\rceil\}$ equal parts.
    Each step has $W_1$ distance at most $h$ by coupling the common mass identically.
    The triangle inequality for $d_1$ and $h\le1/m$ give \eqref{eq:unify}.

    Embed $M_m$ as $\lfloor n/m\rfloor$ identical blocks and extend by zero on the remaining coordinates.
    Denote the unit of these blocks by $f$ and its normalized trace by $\gamma\ge1/2$.
    Use the same symbols for embedded projections and laws, extending unitaries by the identity off $f$.
    Lemma~\ref{lem:laws} gives
    \begin{equation}\label{eq:twoinputs}
        W_p(\mu,\nu)\le (2/m)^{1/p}\le 2e/m,\qquad
        W_p(\mu,\delta_{P_0})\le (C\log m/\sqrt m)^{1/p}.
    \end{equation}
    Here we used $\|P-R\|_p^p\le\|P-R\|_1$.

    Suppose $K\le\log m$, since otherwise the desired estimate already holds.
    By \eqref{eq:unify} and \eqref{eq:twoinputs},
    $$
        d_p(Q(\mu),P_0)^p\le
        \log m\,\big((C\log m/\sqrt m)^{1/p}+1/m\big)\le 1/16
    $$
    for sufficiently large $m$, uniformly for $1\le p\le2$.
    By Lemma~\ref{lem:corner} with $\N$ a full matrix algebra, the output in the corner is repeated identically in all the copies.
    The diagonal symmetries of $\mu$ force each copy to be a diagonal projection
    $Y=\diag(\xi_1,\ldots,\xi_m)$ with random entries in $\{0,1\}$.
    For $z_i=\E\xi_i$ we thus have
    $$
        \frac{\gamma}{m}\sum_i|z_i-\ind_{\{i>k\}}|
        \le d_p(Q(\mu),P_0)^p .
    $$
    Lemma~\ref{lem:mask} applies.

    The same random entries occur in the output for $\nu$, conjugated by $U$.
    Since $p\le2$, using the unnormalized trace on one copy gives
    \begin{align*}
        d_p(Q(\mu),Q(\nu))^p
        &\ge\frac{\gamma}{m}\E\Tr (Y-UYU^*)^2\\
        &=\frac{\gamma}{m}\sum_{i,j}|U_{ij}|^2\E|\xi_i-\xi_j|\\
        &\ge\frac{\gamma}{m}\sum_{i,j}|U_{ij}|^2|z_i-z_j|
          \ge c\,\frac{\log m}{m}.
    \end{align*}
    The equality uses $\xi_i^2=\xi_i$ and the row and column sums of $(|U_{ij}|^2)$.
    Equations \eqref{eq:unify} and \eqref{eq:twoinputs} now give $K\ge c'\log m$ as required.
\end{proof}

\section{The trace norm on a finite algebra}\label{sec:finite}

We finish Theorem~\ref{th:algebra} by showing that the matrix obstruction survives arbitrary multiplicities and arbitrary nonzero corner traces.

\begin{proof}[Proof of Theorem~\ref{th:algebra}]
    Section~\ref{sec:obstruction} settles the first assertion.
    The second follows from \eqref{eq:mean} and Lemmas~\ref{lem:chain} and~\ref{lem:threshold}.
    At $p=1$ the estimate $Ch\log(e/h)$ gives all exponents below one.

    Suppose there is an admissible rule with finite Lipschitz constant $K$ at $p=1$.
    In a corner $f\M f=M_m(\N)$ use the scalar matrix inputs of Section~\ref{sec:lower} for even $m$.
    Compress the outputs as in Lemma~\ref{lem:corner}.
    Input distances are multiplied by $\tau(f)$ upon embedding.
    The distance of the compressed profiles in the normalized corner is at most the original output distance divided by $\tau(f)$.
    Thus the compressed comparison still has constant $K$.

    The output for $\mu$ in that corner is diagonal with central projection entries $\xi_i$.
    Put $z_i=\E\sigma(\xi_i)$.
    If $K\le\log m$, comparison with $P_0$ gives the hypothesis of Lemma~\ref{lem:mask} for large $m$.
    In the squared trace calculation in the proof of Theorem~\ref{th:main} replace $\E|\xi_i-\xi_j|$ by $\E\sigma(|\xi_i-\xi_j|)$.
    Indeed the central entries commute and $(\xi_i-\xi_j)^2=|\xi_i-\xi_j|$.
    The latter expectation again dominates $|z_i-z_j|$.
    Thus $K\ge c\log m$, regardless of the trace of the corner.

    We recall why bounded sizes of systems of matrix units imply subhomogeneity.
    Choose a system of maximal size $m$ with diagonal projections $e_1,\ldots,e_m$ and sum $f$.
    The corner $e_1\M e_1$ is abelian, since otherwise two orthogonal equivalent subprojections there, copied into all $m$ corners, would give a system of size $2m$.
    Let $z$ be the central support of $e_1$.
    Then $f\le z$.
    If $z-f\ne0$, we have $(z-f)\M e_1\ne0$ since the join of all unitary conjugates of $e_1$ is $z$.
    Polar decomposition would give a nonzero subprojection of $z-f$ equivalent to one in $e_1$.
    Copying the latter into each $e_i$ gives a system of size $m+1$.
    Hence $f=z$, and $z\M$ is a matrix algebra over an abelian algebra.
    Take a maximal family of orthogonal central summands of this size using the same argument in successive complements, or equivalently by Zorn's lemma.
    Their sum is homogeneous of size $m$, since products of abelian algebras are abelian.
    The complementary summand has strictly smaller maximal size if nonzero.
    Induction proves the claim.
    The preceding lower bound for even sizes suffices since a larger system contains every smaller one.

    The estimate in even corners and the constant inputs give the asserted lower bound when the largest matrix size is $N$.
    For the converse use the modified rule on each homogeneous summand.
    The proof in Section~\ref{sec:upper} at $p=1$ gives, for any two positive contractions in $M_j$,
    $$
        \|F(A)-F(B)\|_1\le d_1(E_{F(A)},E_{F(B)})
        \le C\log(ej)\|A-B\|_1 .
    $$
    Indeed the proof there uses only the bound on the distance between the means, and the first inequality follows by integration.
    For $j=1$ take $F$ to be the identity.
    To justify integration of the matrix estimate, on each summand represent the abelian coefficient algebra as $C(K)$.
    The function $F$ is continuous in the matrix entries by the preceding estimate, so its pointwise application to the mean gives a continuous matrix field.
    Taking its spectral projections in the algebra yields an admissible rule, using the same threshold on all summands.
    The trace is an integral of normalized matrix traces against a finite measure on $K$, by cyclicity and the representation theorem for positive functionals.
    Integrated trace distances of spectral projections agree with the corresponding integrals of the matrix distances.
    Indeed approximate $\ind_{[s,1]}$ from above by bounded continuous ramps decreasing to it.
    Normality gives convergence in trace norm in the algebra, and pointwise matrix convergence and dominated convergence give the integral identity.
    One can use the ramps $\max(0,\min(1,1+j(t-s)))$ to ensure joint measurability.
    Summing the inequalities and applying \eqref{eq:mean} gives the required bound $C\log(eN)$.
    The weights of the summands enter both integrated distances in exactly the same way.
    In particular even a summand of arbitrarily small positive trace can force the dimension-dependent lower estimate.
\end{proof}

\section{Exact cost of the original spectral rule}\label{sec:tree}

We now work in $M_n$.
In this section write $|X|_1=\Tr|X|$ for the unnormalized trace norm, also for rectangular matrices.
The normalization cancels in the ratio in Theorem~\ref{th:exact}.

\subsection*{Motion of the spectral projections}
Let $A$ have simple eigenvalues $0<\lambda_1<\cdots<\lambda_n<1$, put $g_k=\lambda_{k+1}-\lambda_k$, and express a self-adjoint perturbation $H$ in this eigenbasis.
For $1\le k<n$ set
$$
    C_k(H)=\left(\frac{H_{ij}}{\lambda_j-\lambda_i}\right)_{i\le k<j}.
$$
We first compute the speed of the whole profile.

\begin{lemma}\label{lem:speed}
    We have
    \begin{equation}\label{eq:speed}
        \lim_{t\to0}\frac{n\,d_1(E_A,E_{A+tH})}{|t|}
          =\sum_{i=1}^n|H_{ii}|+2\sum_{k=1}^{n-1}g_k|C_k(H)|_1 .
    \end{equation}
\end{lemma}

\begin{proof}
    For small $t$ the eigenvalues and spectral projections vary differentiably.
    This follows by integrating the resolvent around disjoint circles enclosing the simple eigenvalues and then taking traces against $A+tH$.
    The derivative of $\lambda_i$ is $H_{ii}$, by differentiating the eigenvalue equation.
    On a common part of the $k$-th gaps the two profiles compare the projections onto the top $n-k$ eigenvectors.
    Differentiating $P^2=P$ shows that the derivative of this projection has zero diagonal blocks.
    Differentiating $(A+tH)P=P(A+tH)$ gives the upper right block $C_k(H)$ at zero.
    The derivative has trace norm $2|C_k(H)|_1$.
    The length of the common part tends to $g_k$.

    The interval between the old and new $i$-th eigenvalues has length $|t|\,|H_{ii}|+o(|t|)$.
    Throughout its interior the two projections converge, up to interchanging them, to nested projections differing by rank one.
    Their unnormalized distance is $1+o(1)$.
    These intervals are disjoint for small $t$, and outside all the indicated intervals the projections agree at zero or the identity.
    Adding the contributions proves \eqref{eq:speed}.
\end{proof}

The right side of \eqref{eq:speed} is subadditive and absolutely homogeneous in $H$.
By the spectral decomposition of $H$, its supremum on $|H|_1\le1$ is therefore attained on rank-one projections.
Write $H=uu^*$, $\|u\|_2=1$, and $p_i=|u_i|^2$.
The first sum then equals one.

\subsection*{Ordering the gaps}
For a full binary tree on consecutive leaves $1,\ldots,n$ assign a mass $p_i$ to each leaf.
For a set of leaves $I$ write $p(I)=\sum_{i\in I}p_i$.
At an internal vertex with left and right leaf sets $I,J$ charge the amount $2\sqrt{p(I)p(J)}$.
Denote by $B_n$ the largest total charge over all such trees and all probability vectors.

\begin{lemma}\label{lem:clocks}
    For all strictly positive gaps $g_k$ and all unit vectors $u$,
    $$
        2\sum_{k=1}^{n-1}g_k|C_k(uu^*)|_1\le B_n .
    $$
\end{lemma}

\begin{proof}
    Give each gap $k$ an independent exponential clock of rate $g_k$.
    Starting with all leaves in one interval, split the interval containing the gap when its clock rings.
    At that split let $I_k,J_k$ be the resulting two intervals.
    For $i\le k<j$, the event that $i\in I_k$ and $j\in J_k$ means exactly that clock $k$ rings first among the gaps $i,\ldots,j-1$.
    Its probability is
    $$
        \int_0^\infty g_k\exp\left(-t\sum_{l=i}^{j-1}g_l\right)\,dt
        =\frac{g_k}{\lambda_j-\lambda_i}.
    $$
    Restricting $u$ to the indicated coordinates and padding by zeros on the respective sides of the gap, we obtain the matrix identity
    $$
        g_k C_k(uu^*)=\E\, u_{I_k}u_{J_k}^* .
    $$
    The trace norm of the matrix inside the expectation is $\sqrt{p(I_k)p(J_k)}$.
    Convexity of the norm and summation over all splits give the bound.
\end{proof}

\begin{lemma}\label{lem:tree}
    The maximum equals $B_n=b_n$.
    A maximizing tree can be obtained by splitting off the rightmost leaf at every step.
\end{lemma}

\begin{proof}
    The charge is homogeneous of degree one in the masses.
    For two subtrees with optimal charges $a,b$ at total mass one, optimizing the split at their parent gives
    \begin{equation}\label{eq:join}
        F(a,b)=\max_{0\le x\le1}\{ax+b(1-x)+2\sqrt{x(1-x)}\}
              =\frac{a+b+\sqrt{(a-b)^2+4}}2 .
    \end{equation}
    This is the larger eigenvalue of the two by two matrix with diagonal $a,b$ and off-diagonal entries one.
    In particular $(F(a,b)-a)(F(a,b)-b)=1$.

    We claim that when $a\ge c$,
    $$
        F(F(a,b),c)\ge F(a,F(b,c)).
    $$
    Put $u=F(a,b)$, $v=F(b,c)$ and $x=F(u,c)$.
    Monotonicity and symmetry give $x>u\ge v$.
    Using the quadratic identity for $u,v,x$ and expanding gives
    $$
        \big((x-a)(x-v)-1\big)(u-b)=(u-v)(x-u)(x-v)\ge0 .
    $$
    Since $u>b$ and $x>\max\{a,v\}$, this proves the claim.

    The tree splitting off one leaf at a time has charge $b_n$ after optimization of its masses, since $b_n=F(b_{n-1},0)$.
    For $i,j\ge1$ we have $F(b_i,b_j)\le b_{i+j}$.
    Indeed $j=1$ gives equality, and by the claim with $c=0$,
    $$
        F(b_i,F(b_j,0))\le F(F(b_i,b_j),0)\le F(b_{i+j},0)
    $$
    in the induction step.
    Induction on the tree using \eqref{eq:join} at the root now bounds the charge of every tree by $b_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exact}]
    Lemmas~\ref{lem:speed}--\ref{lem:tree} bound the speed by $(1+b_n)|H|_1$ in the unnormalized metric.
    Along an affine segment between strictly positive effects strictly below the identity, with simple spectrum at the first endpoint, the discriminant has only finitely many zeros.
    On each interval of simple spectrum the speed bound integrates to the same Lipschitz bound.
    Indeed the distance from a fixed profile has upper right derivative bounded by the speed, so the real mean value inequality for upper derivatives applies.
    Continuity at the exceptional points follows from Lemma~\ref{lem:threshold}.
    Summing over the intervals and approximating arbitrary endpoints by such effects proves the upper bound.
    Equation \eqref{eq:mean} transfers it to input measures.

    To see sharpness take a maximizing mass vector for the tree splitting off the rightmost leaf and let $u_i=\sqrt{p_i}$.
    For $0<\epsilon<1/2$ choose $\lambda_1=1/4$ and $g_k=\epsilon^{n-1-k}/4$.
    All eigenvalues are below $3/4$.
    For fixed $k$ and $i\le k<j$ we have
    $$
        \lim_{\epsilon\downarrow0}\frac{g_k}{\lambda_j-\lambda_i}
        =\begin{cases}1&j=k+1,\\0&j>k+1.\end{cases}
    $$
    Thus $g_k C_k(uu^*)$ tends to a matrix with only column $k+1$ possibly nonzero.
    Its limiting trace norm is $\sqrt{(p_1+\cdots+p_k)p_{k+1}}$.
    The speed in \eqref{eq:speed} tends to $1+b_n$.
    The case $n=1$ follows directly from scalar thresholds.

    For each fixed such $A$ let $H=uu^*$ and take $t>0$ small enough that $A/(1-t)\le1$.
    Let $\xi$ be the law of the profile $E_{A/(1-t)}$ and put
    $$
        \mu=(1-t)\xi+t\delta_0,\qquad
        \nu=(1-t)\xi+t\delta_H .
    $$
    Their means are $A,A+tH$ and $W_1(\mu,\nu)=t/n$ by coupling the common part and using \eqref{eq:mean}.
    First letting $t\downarrow0$ and then $\epsilon\downarrow0$ proves sharpness for $\Qs$.
    The uniqueness argument in Section~\ref{sec:obstruction} gives the assertion about decreasing profiles.
    Finally $b_n-b_{n-1}=1/b_n$ gives $b_n^2-b_{n-1}^2=2-1/b_n^2$.
    Since $b_n^2\ge n-1$, summation yields $b_n^2=2n+O(\log n)$.
    Substituting this estimate once more into the sum gives $b_n^2=2n-\tfrac12\log n+O(1)$.
\end{proof}

We strengthen the lower estimate of Theorem~\ref{th:exact} by allowing arbitrary dependence among the spectral choices.
All that matters is the operator mean and pointwise commutation with it.

\begin{proposition}\label{prop:compat}
    Suppose that on $M_n$ a rule on a common probability space satisfies
    \begin{equation}\label{eq:compat}
        \E Q(\mu)=A_\mu,\qquad [Q(\mu),A_\mu]=0
        \quad\text{almost surely}
    \end{equation}
    for every input law.
    Then its Lipschitz constant from $W_1$ to $d_1$ is at least $1+b_n$.
    No equivariance or monotonicity is required for this bound.
\end{proposition}

\begin{proof}
    Suppose the Lipschitz constant $L$ is finite and $n\ge2$.
    Use the same $A,H,\mu,\nu$ as in the sharpness argument, with $\epsilon$ fixed and $t\downarrow0$.
    All $p_i$ in the maximizing mass vector may be taken positive by \eqref{eq:join}, since every optimal split of positive mass is interior.
    Write $P_i(t)$ for the ordered one-dimensional spectral projections of $A+tH$.
    By \eqref{eq:compat} the outputs have the form
    $$
        \sum_i\xi_i P_i(0),\qquad \sum_i\eta_i P_i(t),
        \qquad \xi_i,\eta_i\in\{0,1\},
    $$
    with expectations of the bits equal to the respective eigenvalues.
    The bits may depend on $t$.
    The expected unnormalized trace distance between the two outputs is at most $Lt$.

    If the two lists of bits differ, the distance is at least
    $(1-O_A(t))\sum_i|\xi_i-\eta_i|$ by differentiability of the projections and finiteness of the set of lists.
    Hence the probability of different lists is $O_A(t)$, with $L$ fixed.
    The expected cost on this event is at least $(1-O_A(t))t$ since the sums of the expected bits differ by $t\Tr H=t$.
    Pass to a subsequence along which the joint distribution of the lists converges.
    The limit is supported on identical lists with common law denoted by $\pi$.
    Its coordinate means are $\lambda_i$.
    On an identical list $\xi$ the derivative is the self-adjoint matrix $V_\xi$ with zero diagonal and entries
    $$
        (V_\xi)_{ij}=\frac{(\xi_j-\xi_i)H_{ij}}{\lambda_j-\lambda_i}
        \qquad(i\ne j),
    $$
    by the same differentiation as in Lemma~\ref{lem:speed}.
    Dividing by $t$ before taking the limit therefore gives
    \begin{equation}\label{eq:bits}
        L\ge1+\E_\pi |V_\xi|_1 .
    \end{equation}

    Let $q_i=\pi(\xi_i\ne\xi_{i+1})$.
    The means give $q_i\ge g_i$.
    Write $\mathbf p=(p_1,\ldots,p_n)$.
    Compression to these two coordinates in \eqref{eq:bits} gives
    $q_i\le Lg_i/(2\sqrt{p_i p_{i+1}})$.
    Thus the probability that the first change of bit is at gap $k$ is at least
    $$
        g_k-\sum_{i<k}q_i\ge g_k(1-O_{n,L,\mathbf p}(\epsilon)),
    $$
    since $g_i/g_k=\epsilon^{k-i}$ for $i<k$ and the masses are fixed.
    On this event compress $V_\xi$ to the first $k+1$ coordinates.
    Only the last row and column can be nonzero in the compression, so
    $$
        |V_\xi|_1\ge 2\left(\sum_{i=1}^k
              \frac{p_i p_{k+1}}{(\lambda_{k+1}-\lambda_i)^2}\right)^{1/2}.
    $$
    The events are disjoint.
    Multiplying these bounds by their probabilities, summing and letting $\epsilon\downarrow0$ in \eqref{eq:bits} yields
    $$
        L\ge1+2\sum_{k=1}^{n-1}\sqrt{(p_1+\cdots+p_k)p_{k+1}}=1+b_n .
    $$
    At $n=1$ the two point masses already give the result.
\end{proof}

In particular the bound holds for every admissible mean-preserving rule whose output law depends only on the input mean.
Indeed one may replace the input by the law of $E_{A_\mu}$.
This law is invariant under conjugation by $\exp(iA_\mu)$.
Condition \eqref{eq:rules} therefore forces the output to commute with $A_\mu$, since $x\mapsto e^{ix}$ is injective on $[0,1]$.
The property passes to the original output by equality in law.

The rule $\Qi$ retains monotonicity and changes the operator mean to $F(A_\mu)$.
The optimal leading constant for unrestricted admissible reconstruction in the trace norm remains open.

\end{document}